\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=27mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amsthm}
\usepackage{microtype}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}

\newcommand{\C}{\mathbb C}

\newcommand{\F}{\mathbb F}
\newcommand{\cardc}{\mathfrak c}

\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\AS}{\wp}
\newcommand{\ab}{\mathrm{ab}}

\newcommand{\Cx}{\mathcal C}
\hypersetup{pdftitle={Borel fields with no Borel algebraically closed extension},pdfauthor={Zirun Nie}}
\AtBeginDocument{\fontsize{12bp}{19bp}\selectfont}
\begin{document}
\begin{center}
{\fontsize{19bp}{23bp}\selectfont\bfseries Borel fields with no Borel\\ algebraically closed extension\par}
\vspace{6pt}{\large Zirun Nie\par}
{\small Qiuzhen College, Tsinghua University\par}
\vspace{3pt}Version 2.0, 18 December 2026
\end{center}
\noindent\textbf{Abstract.}
Montalbán and Nies asked whether every Borel field embeds by a Borel map in an algebraically closed Borel field. We construct a counterexample $F$ over $\C$ in which each countable set lies in a rational function field over $\C$. For every sequence $s$ in $F$ we can embed $\C(s)$ in one fixed algebraically closed Borel field, Borelly in $s$. Such a rule can respect a group of reorderings exactly when each orbit on the positions is finite. Even one infinite orbit prevents invariant embeddings of $\mathbb Q(s)$. The construction works over any standard Borel base in every characteristic. For every extension admitting a Borel presentation over $F$, the abelianization of the absolute Galois group is a product of continuum many copies of $\widehat{\Z}$. The obstruction comes from a contractible Polish group built from two measurable functions. Cutting a square into strips turns a local homomorphic choice of roots into a global one, contradicting the order of a root of unity.

\section{Borel embeddings into algebraically closed fields}

Suppose we want to adjoin a square root of every element of a Borel field $F$. For a single element, the extra requirement that arithmetic be Borel costs little. If $a$ has no square root in $F$, use pairs in $F^2$ and multiply by the rule
\[
               (x,y)(u,v)=(xu+ayv,xv+yu).
\]
The element $(0,1)$ is the desired root. A countable list poses no difficulty either. We can take a tower of finite extensions and give each element a name at the first stage at which it occurs.

The problem changes when $a$ ranges over all of an uncountable field. Montalbán and Nies \cite[Question 2.8]{mn} ask for an algebraically closed Borel field and a Borel embedding of $F$ into it. They allow the target to contain arbitrary transcendental elements. The standard Borel version of the question is Problem~5.2 in the Tianyuan list \cite{tiany}.

We call a field \emph{standard Borel} if its underlying space is standard Borel and its addition and multiplication are Borel. Field embeddings preserve $1$. Subtraction and inversion on the nonzero elements are Borel by uniqueness and the Borel isomorphism theorem. In the first statement $\C$ carries its usual Borel structure.

\par\penalty-250
\begin{theorem}\label{th:complex}
There is a standard Borel field $F$ containing $\C$ as a Borel subfield with the following properties.
\begin{enumerate}
\item Each countable subset of $F$ is contained in a Borel subfield of the form $\C(t_i:i\in J)$, where $J$ is at most countable and the $t_i$ are algebraically independent over $\C$.
\item In any standard Borel extension $K$ with a Borel inclusion of $F$, some element of $F$ has no square root in $K$.
\end{enumerate}
\end{theorem}

How much of the failure can one see by considering countable lists? Put $J(s)=J(s_0,s_1,\ldots)$ for a sequence $s$ in an extension of $J$. An assignment of embeddings $i_s:J(s)\to\Omega$ is \emph{Borel} if the set of pairs $(s,x)$ with $x\in J(s)$ is Borel and $(s,x)\mapsto i_s(x)$ is Borel on this set. A group $\Gamma$ of permutations of $\N$ acts on sequences by permuting their positions. We ask whether the embedding can be chosen independently of these reorderings, that is, whether $i_{\gamma s}=i_s$ for $\gamma\in\Gamma$. The two domains coincide.

\begin{theorem}\label{th:order}
For the field $F$ of Theorem~\ref{th:complex} the following hold.
\begin{enumerate}
\item There is an algebraically closed standard Borel field $\Omega$ over $\C$ and a Borel assignment of embeddings $i_s:\C(s)\to\Omega$ fixing $\C$. If two sequences agree on an initial segment, the embeddings agree on the field it generates over $\C$. The algebraic closures of the images in $\Omega$ form a Borel family.
\item Fix any group $\Gamma$ of permutations of $\N$. There exists a $\Gamma$-invariant Borel assignment of embeddings of $\C(s)$ fixing $\C$ into a fixed algebraically closed standard Borel field if and only if every $\Gamma$-orbit on $\N$ is finite. When one orbit is infinite, even embeddings of $\mathbb Q(s)$ on injective sequences alone are impossible with these invariance and measurability requirements.
\end{enumerate}
\end{theorem}

For example, one can allow arbitrary reorderings within each block of a partition into finite blocks, with no bound on their sizes. Allowing every adjacent swap is impossible. So is invariance under the powers of a single bilateral shift, indexing the list by $\Z$. Part (2) asks for no compatibility between a field and a larger one. It only compares listings of the same generators.

The simplest obstruction uses just one element of order two. A choice of square roots on a group has a multiplication error in $\{1,-1\}$. On the group we build, measurability forces this error to be removable. A multiplicative choice would send the element of order two to an element of order dividing two. Its square, however, must be $-1$. The difficulty is to put this argument inside a field. Taking all functions with values in $\{1,-1\}$ would give a distinct involution for each measurable subset of an interval, up to null sets. In a field there is room for only one.

Here is how to keep just the constant involution. On the unit interval $I$ take a measurable function $u$ with values in $\Z/2\Z$. Include in its description an integer-valued function $w$ on the square with
\[
                 w(s,t)\bmod 2=u(s)-u(t)
                 \quad\text{almost everywhere.}
\]
Add the pairs coordinatewise. If twice a pair vanishes, then $w=0$, so $u$ is constant almost everywhere. The second coordinate also supplies a way to build a lift out of small pieces. Cutting $w$ into strips alone would violate the displayed equation. We will cut two \emph{unconstrained} functions and prove that the resulting lift is independent of their choice. This distinction is the main point of Section~\ref{sec:group}.

\subsection{The relative statements}

For an extension $K/F$ we allow a Polish space $Z$ of names and a Borel equivalence relation $E$ with $K=Z/E$. We require the graphs of addition and multiplication on names to be Borel, and likewise the single relation
\[
                    \{(a,z)\in F\times Z:[z]_E=a\text{ in }K\}.
\]
We call this a \emph{Borel presentation over $F$}. It is the quotient convention of \cite[Definition 2.4]{mn} with constants indexed by $F$. The relation for the constants is uniform in $a$. No choice of one name from each class is required. A standard Borel extension with a Borel inclusion is a special case, after choosing a compatible Polish topology.

Write $\cardc=2^{\aleph_0}$ and let $G_K$ be the absolute Galois group of $K$ with its profinite topology. We use topological abelianization, taking the quotient by the closure of the commutator subgroup. An exponent on a profinite group denotes a product with the product topology. We choose compatible separable closures for restriction of characters, which is independent of this choice.

\begin{theorem}\label{th:main}
Let $B$ be any standard Borel field. There is a perfect standard Borel field $F$ with a Borel embedding of $B$ satisfying the following statements.
\begin{enumerate}
\item Let $M$ be the perfect closure of the compositum of $B$ with an algebraic closure of its prime field in $F$. It is a Borel subfield. Every countable subset of $F$ is contained in the perfect closure in $F$ of a rational function field in at most countably many variables over $M$. Each finite subset lies in a rational function field in finitely many variables over $M$.
\item For every field $K$ with a Borel presentation over $F$,
\[
                    G_K^{\ab}\ \cong\ \widehat{\Z}^{\,\cardc}.
\]
For every prime $q$ the image of
\[
          \Hom_{\rm cont}(G_F,\F_q)\longrightarrow
          \Hom_{\rm cont}(G_K,\F_q)
\]
has dimension $\cardc$ over $\F_q$. For each such $K$ one can choose a continuous surjection $G_F\to\widehat{\Z}^{\,\cardc}$ which stays surjective on composition with $G_K\to G_F$.
\end{enumerate}
\end{theorem}

The field $F$ has cardinality $\cardc$, as does any $K$ in this statement. In particular, the dimensions in (2) are as large as possible. The construction gives a more precise assertion about which equations fail to acquire roots. A meager set is a countable union of nowhere dense sets. In characteristic $p>0$ write $\AS(y)=y^p-y$.

\begin{theorem}\label{th:param}
The field $F$ in Theorem~\ref{th:main} admits the following fixed families.
\begin{enumerate}
\item There is one contractible abelian Polish group $A$ and an injective Borel homomorphism $j:A\to F^\times$ such that, for every $K$ as above and every prime $q$ different from the characteristic,
\[
               \{u\in A:j(u)\in K^{\times q}\}
               \quad\text{is meager in }A.
\]
\item In characteristic $p>0$ there are a contractible abelian Polish group $W$ of exponent $p$ and an injective additive Borel map $X:W\to F$ such that
\[
               \{w\in W:X(w)\in\AS(K)\}
               \quad\text{is meager in }W
\]
for every such $K$.
\end{enumerate}
Given countably many targets $K$, a single Cantor set in $A$ gives linearly independent classes in $K^\times/K^{\times q}$ for all these targets and all the indicated primes simultaneously. In (2) one can likewise choose a single Cantor set in $W$ for the additive quotients $K/\AS(K)$.
\end{theorem}

Taking $B=\C$ and $q=2$ gives Theorem~\ref{th:complex}, with the Borel assertion about rational subfields justified in Section~\ref{sec:localfields}. The same proof works over every algebraically closed standard Borel base of characteristic zero.

\subsection{Relation to earlier work}

Hjorth and Nies \cite{hn} constructed a complete consistent Borel theory with no Borel model. Section~\ref{sec:consequences} gives such a theory by naming a field in the language of algebraically closed fields. The positive statement of Theorem~\ref{th:order} uses ordinary Puiseux series. For its generalization to positive characteristic in Section~\ref{sec:order} we use a result on Hahn presentations \cite{hahn}.

The first version of this paper \cite{first} proved the negative answer and the conclusion about absolute Galois groups. Its multiplicative argument used a moving singularity of a circle-valued Sobolev map, separately for each prime. The construction here gives the prescribed base, the rational subfields, the order obstruction and the simultaneous family in Theorem~\ref{th:param}. The proof for square roots uses only Sections~\ref{sec:local}--\ref{sec:ring}. The extra work in positive characteristic concerns cyclic extensions of degree equal to that characteristic.

\section{A local correction on the parameter group}\label{sec:local}

We use the conventions of Kechris \cite{kechris}. A set has the Baire property if it differs from an open set by a meager set. Analytic sets have this property. Write $\Cx$ for the $\sigma$-algebra generated by analytic sets on a standard Borel space. Inverse images under Borel maps preserve $\Cx$, and its members on Polish spaces have the Baire property. The Jankov--von Neumann uniformization theorem gives a $\Cx$-measurable choice from a nonempty analytic section on a standard Borel parameter space when all sections are nonempty.

We will sometimes need a finite-valued function to have the Baire property after precomposition by \emph{every} Borel map from a Polish space. This holds for a $\Cx$-measurable function. The extra care matters when we later evaluate functions on a small subgroup, where a meager exceptional set in the ambient group could contain the whole subgroup.

\begin{lemma}\label{lem:local}
Let $P$ be an abelian Polish group, written additively. Let $D$ be a countable abelian group and $c:P^2\to D$ a $\Cx$-measurable function satisfying
\[
             c(x,h)+c(x+h,y)=c(h,y)+c(x,h+y).                  \tag{1}
\]
There are a symmetric open identity neighborhood $U$ and a function $b:U\to D$ such that
\[
            c(h,k)=b(h)+b(k)-b(h+k)\quad(h,k,h+k\in U).         \tag{2}
\]
For every Borel map $f:S\to U$ from a Polish space, $b\circ f$ has the Baire property.
\end{lemma}
\begin{proof}
Since the range is countable, some value of $c$ occurs on a comeager subset of a nonempty open rectangle $O\times V$. Choose nonempty open $O_0\subset O$, $V_0\subset V$ and a symmetric open neighborhood $U$ of zero so that
\[
                  O_0+U\subset O,\qquad U+V_0\subset V.
\]
Shrinking $U$ further, arrange $O_0\cap(O_0-h)\ne\varnothing$ for each $h\in U$.

Fix any $h\in U$. On a comeager subset of $O_0\times V_0$ the second and fourth terms in (1) equal the chosen value, by translation of the rectangle. Hence $c(x,h)=c(h,y)$ there. By the Kuratowski--Ulam theorem there is a unique $b(h)$ with
\[
                c(x,h)=b(h)\quad\text{for comeager many }x\in O_0.
\]
Indeed one can fix a single $y$ with comeager section in $O_0$. This argument is valid for each $h$, with the comeager set allowed to depend on $h$.

For $h,k,h+k\in U$ take $x$ in the nonempty open set $O_0\cap(O_0-h)$ satisfying the three generic identities for $c(x,h)$, $c(x+h,k)$ and $c(x,h+k)$. Substituting in (1) proves (2).

For $d\in D$, the set $\{(s,x)\in S\times O_0:c(x,f(s))=d\}$ has the Baire property. Replace it by an open set modulo a meager set. By Kuratowski--Ulam, outside a meager set of $s$ the sections differ by a meager set. The open section is comeager exactly when it meets every nonempty member of a countable open basis of $O_0$. This is a Borel test on $s$, since projections of open sets are open. The parameters with $b(f(s))=d$ thus have the Baire property.
\end{proof}

For Borel $c$ the same construction gives Borel $b$. Indeed, for a Borel subset of a product of Polish spaces, having a comeager section in a prescribed nonempty open set is Borel in the parameter. For open subsets use the basis test just given. This property for all open tests is preserved under countable intersections. For complements use the fact that a section with the Baire property is meager on an open set exactly when it is comeager on no nonempty basic open subset of that set. For the field argument the weaker conclusion in Lemma~\ref{lem:local} matters, since uniformization gives names of roots with only $\Cx$-measurability.

\begin{corollary}\label{cor:section}
Suppose an abstract abelian group extension of $P$ by $D$ has a set-theoretic section $s$ with $\Cx$-measurable defect $c(x,y)=s(x)+s(y)-s(x+y)$ in the kernel $D$. On $U$ as above,
\[
                            \lambda(h)=s(h)-b(h)
\]
is a lift with $\lambda(h+k)=\lambda(h)+\lambda(k)$ whenever $h,k,h+k\in U$.
\end{corollary}
\begin{proof}
Associativity gives (1), and (2) gives the assertion.
\end{proof}

In multiplicative notation replace sums by products and subtraction by division. The lift takes the identity to the identity and respects inverses in $U$. We use the additive notation on a parameter group even when the values of the homomorphism multiply.

\begin{lemma}\label{lem:names}
Let $P$ be an abelian Polish group. Let $j:P\to F^\times$ be a Borel homomorphism, $q$ a prime different from the characteristic, and assume $F$ contains all $q$th roots of unity. For a Borel presentation of $K$ over $F$, the subgroup of $u$ for which $j(u)$ has a $q$th root in $K$ is analytic. If nonmeager, it is open and on it one can choose roots with $\Cx$-measurable defect in $\mu_q$. The same statements hold in characteristic $p>0$ with $j:P\to(F,+)$, the map $\AS$ in place of the power map, and kernel $\F_p$.
\end{lemma}
\begin{proof}
On names, equality of two field terms with constants from $F$ is a Borel relation, uniformly in the finitely many parameters from $F$. Existentially supply names for the intermediate results and the named parameters. All the tests are Borel, so term equality is analytic. The same argument using inequivalence of the final names makes the complement analytic, by totality and uniqueness in the quotient. This proves the assertion by the analytic separation theorem.

The relation between a parameter and a name for a root is therefore Borel, and its projection is analytic. This projection is a subgroup by the homomorphism property of the two maps involved. If nonmeager it is open by the Pettis theorem. On this open subgroup, which is Polish, uniformize the root relation by a $\Cx$-measurable map to $Z$. Passing to the underlying elements gives a section of the pullback extension, whose elements in the multiplicative case are pairs $(u,r)$ with $r^q=j(u)$.

For each $d\in\mu_q$ test whether the two roots at $x,y$ multiply to $d$ times the root at $x+y$. This is a Borel relation on three names. The triple of chosen names is $\Cx$-measurable because the parameter maps are Borel. Exactly one of these finitely many tests holds. Thus the defect is $\Cx$-measurable. For the additive case use the tests $r_x+r_y=r_{x+y}+d$, $d\in\F_p$.
\end{proof}

\section{Prescribing torsion with two functions}\label{sec:group}

We give a construction for an arbitrary countable abelian group $T$, written additively. In the field application it will be the group of all roots of unity. Choose a countable free abelian group $C$ and a surjection $\rho:C\to T$. Write $D=\ker\rho$. All three groups are discrete.

For a countable discrete group $H$, write $L^0(I,H)$ for measurable functions modulo almost everywhere equality, with $I=[0,1]$ carrying Lebesgue probability measure. Use the distance
\[
                  d(f,g)=\Pr[f\ne g].
\]
Use the same convention on the square. These groups are Polish. Simple functions on rational intervals or rectangles are dense. From a Cauchy sequence choose a subsequence with summable successive distances. It is eventually constant at almost every point, which gives the limit. Each space contracts to zero by restricting to the part where the first coordinate is at most $t$ and moving $t$ from $1$ to $0$. The distance between two truncated functions is at most the original distance plus the change in $t$.

Define $\delta f(s,t)=f(s)-f(t)$. Then $d(\delta f,0)\le 2d(f,0)$ and the kernel consists of constants, by Fubini. Set
\[
 A=\{(u,w)\in L^0(I,T)\times L^0(I^2,C):\rho w=\delta u\}.
                                                        \tag{3}
\]
This is a closed subgroup. We use $T$ also for the subgroup of pairs $(a,0)$ with $a$ constant.

\begin{lemma}\label{lem:fibre}
The group $A$ is contractible. The copy of $T$ in $A$ is closed and discrete, and each countable subgroup of $A/T$ is free abelian.
\end{lemma}
\begin{proof}
Choose any section $\sigma:T\to C$ with $\sigma(0)=0$. The map
\[
           (u,w)\longmapsto (u,\delta(\sigma u)-w)
\]
is a homeomorphism onto $L^0(I,T)\times L^0(I^2,D)$. Its inverse has the same formula, interpreting the second coordinate in $C$. Composition with a map on a discrete alphabet does not increase the distance. This proves continuity both ways and gives the contraction. Distinct constant pairs have distance one in the first coordinate.

The kernel of $(u,w)\mapsto w$ is exactly $T$. Thus $A/T$ embeds algebraically into $L^0(I^2,C)$. Let $H$ be a countable subgroup of the latter group. Choose representatives for its elements. Off one null set every addition identity in $H$ holds pointwise, since there are only countably many. For each nonzero element choose a point off this null set where it is nonzero, and then a basis coordinate in $C$ detecting that value. These evaluations embed $H$ in a countable product of copies of $\Z$. Specker's theorem \cite{specker} gives freeness.

Here is the part of that theorem we need. Enumerate a countable subgroup of $\Z^{\N}$ and let $H_i$ be its intersection with the rational span of the first $i$ elements in $\mathbb Q^{\N}$. Finitely many coordinates separate the points of this finite-dimensional span, since each new coordinate can be chosen to lower the dimension of the common kernel until it vanishes. Hence $H_i$ is a subgroup of a finite product of copies of $\Z$ and is finitely generated free. The quotient $H_{i+1}/H_i$ is finitely generated and torsion-free, so a basis of $H_i$ extends to one of $H_{i+1}$. Their union works.
\end{proof}

\subsection{Extending a local choice}

Consider the unrestricted coordinates
\[
 E_0=L^0(I,C)\times L^0(I^2,D),\qquad
 \pi(x,y)=(\rho x,\delta x-y).
\]
The continuous epimorphism $\pi:E_0\to A$ has continuous section
$(u,w)\mapsto(\sigma u,\delta(\sigma u)-w)$ and kernel
\[
        \{(v,\delta v): v\in L^0(I,D)\}.                         \tag{4}
\]
A section of the underlying spaces suffices here. It need not respect addition.

\begin{proposition}\label{prop:strip}
Let $p:H\to L$ and $j:A\to L$ be homomorphisms of abelian groups. Suppose that on an open neighborhood $U$ of zero in $A$ there is a map $\lambda:U\to H$ with $p\lambda=j|_U$ and
\[
 \lambda(a+b)=\lambda(a)+\lambda(b)\qquad(a,b,a+b\in U).
\]
There exists a homomorphism $S:A\to H$ with $pS=j$. No topology is required on $H$ or $L$.
\end{proposition}
\begin{proof}
Choose $\epsilon>0$ such that if both coordinates of $z\in E_0$ have support of measure less than $\epsilon$, then $\pi z\in U$. This follows from continuity at zero. Partition $I$ into $m$ intervals of equal length with $1/m<\epsilon$. For $z=(x,y)$, let $P_i z$ restrict $x$ to the $i$th interval and $y$ to the corresponding vertical strip, setting both to zero elsewhere. Put
\[
                  R(z)=\sum_{i=1}^m\lambda(\pi P_i z).
\]
Each summand is additive on all of $E_0$, since the images of $P_i z,P_i z'$ and $P_i(z+z')$ all project into $U$. Also $pR(z)=j(\pi z)$.

To descend to $A$ we must kill (4). If both supports of $z$ have measure less than $\epsilon$, the same holds for \emph{every partial sum} of the $P_i z$. Repeated local additivity then gives $R(z)=\lambda(\pi z)$. In particular $R$ vanishes on $(v,\delta v)$ whenever $v$ has support of measure less than $\epsilon/2$. Indeed, $\delta v$ is supported in the union of a horizontal and a vertical strip over the support of $v$. Split any $v$ into finitely many restrictions to intervals shorter than $\epsilon/2$. Additivity of $R$ gives vanishing on the entire kernel. Thus $R=S\pi$ as required.
\end{proof}

In particular, every abelian extension of $A$ by a countable group with a $\Cx$-measurable section defect splits as an abstract extension. Apply Corollary~\ref{cor:section} and Proposition~\ref{prop:strip} with $j$ the identity. For a Borel defect the splitting can be taken Borel in section coordinates. Indeed the correction is Borel by Lemma~\ref{lem:local}, the finite sum uses the Borel group law in those coordinates, and we can compose with the displayed continuous section of $\pi$. Richter \cite{richter} proves Borel splitting for finite-dimensional real vector groups with countable kernels. Here the group can contain any prescribed countable torsion group as its full torsion subgroup.

\begin{proposition}\label{prop:kum}
Suppose $T$ has an element $a$ of order $q$ for a prime $q$ different from the characteristic of a standard Borel field $F$. Let $j:A\to F^\times$ be a Borel homomorphism with $j(a)\ne1$. For every $K$ with a Borel presentation over $F$, the subgroup $\{u:j(u)\in K^{\times q}\}$ is meager in $A$.
\end{proposition}
\begin{proof}
As $q$ is prime, $j(a)$ still has order $q$. Its powers supply all $q$th roots of unity. If the subgroup were nonmeager, Lemma~\ref{lem:names} would make it open, hence all of $A$ by connectedness. Correct the chosen roots locally by Corollary~\ref{cor:section}. Proposition~\ref{prop:strip}, with $p$ the $q$th power map on $K^\times$, would then give a homomorphism $S:A\to K^\times$ with $S(u)^q=j(u)$ for all $u$. At $a$ this says
\[
                    1=S(qa)=S(a)^q=j(a)\ne 1.
\]
\end{proof}

\section{Field construction from the parameter group}\label{sec:ring}

We now construct a standard Borel field over the given field $B$. Two issues arise. We must identify the torsion of $A$ with scalars before taking a group algebra, and we need unique Borel names for fractions. In the second step it matters that the coefficients may already fill an uncountable field.

\subsection{The coefficients}

Inside an abstract algebraic closure of $B$ fix an algebraic closure $k$ of the prime field. The compositum $Bk$ has at most countable vector space dimension over $B$, since $k$ is countable. Choose a basis containing $1$. Finite vectors of coefficients, written with no trailing zeros, give a standard Borel extension of $B$. Multiplication uses a fixed countable table of finite vectors.

We will twice use the following description of the perfect closure of a standard Borel field $J$ of characteristic $p>0$. The Frobenius map is a Borel injection. Its range and its inverse on that range are Borel by the Lusin--Souslin theorem. Use the code $(a,m)$ for $a^{1/p^m}$ with $a\in J$ and $m\ge 0$ as small as possible. While $m>0$ and $a$ is a $p$th power, replace $a$ by its unique root and lower $m$ by one. These codes are unique. Compute at a common level by raising the original entries to powers of $p$ and then reduce. All operations and the inclusion of $J$ are Borel. In characteristic zero the perfect closure is $J$ itself. Apply this construction to $Bk$ to get $M$.

\subsection{The ring}

Take for $T$ the group of roots of unity in $k^\times$, written additively, and let $\iota:T\to M^\times$ denote its inclusion. Use (3) for this one $T$. Write $\Lambda=A/T$ and $\bar u$ for the class of $u\in A$. By Lemma~\ref{lem:fibre}, $\Lambda$ is identified with the image of the second projection on $A$. This projection has countable fibers, so the image is Borel and the projection has a Borel section by Lusin--Novikov. Fix such a section $s:\Lambda\to A$ with $s(0)=0$. The group operations on the image are restrictions of the ambient operations.

For $b,c\in\Lambda$ put
\[
             d(b,c)=\iota\big(s(b)+s(c)-s(b+c)\big).
\]
This is a symmetric normalized Borel cocycle, by commutativity and associativity in $A$. Form the $M$-algebra $R$ of finite formal sums of symbols $e_b$ with
\[
             e_b e_c=d(b,c)e_{b+c},\qquad e_0=1.
\]
The cocycle identity gives associativity. Code sums by lists of nonzero coefficients with distinct indices sorted in a fixed Borel linear order, obtained from a Borel injection into the reals. Ring operations are Borel. The map
\[
            j(u)=\iota\big(u-s(\bar u)\big)e_{\bar u}
                                                        \tag{5}
\]
takes values in the group of units of $R$. Indeed, multiplying the expressions for $u$ and $v$ introduces precisely the scalar needed to obtain the expression for $u+v$. Equality first forces equality of indices and then equality of the elements of $T$. Thus $j$ is an injective Borel homomorphism.

\subsection{Reducing fractions without choosing a global basis}

\begin{lemma}\label{lem:laurent}
The ring $R$ is a domain. If $L\subseteq L'$ are finitely generated subgroups of $\Lambda$, a pair of nonzero relatively prime elements in $R_L=\bigoplus_{b\in L} M e_b$ remains relatively prime in $R_{L'}$.
\end{lemma}
\begin{proof}
A finitely generated subgroup $L$ is free abelian of finite rank. For a basis $b_1,\ldots,b_r$, the assignment $t_i\mapsto e_{b_i}$ identifies $R_L$ with a Laurent polynomial ring over $M$. Each Laurent monomial becomes a nonzero multiple of a distinct $e_b$, accounting for all indices in $L$. Thus $R_L$ is factorial and its units are the nonzero scalar monomials. Any two finite sums lie in such a ring, proving the domain assertion.

As an $R_L$-module, $R_{L'}$ is free, with one $e_b$ for each coset of $L$ in $L'$, choosing a representative of the coset. For relatively prime $f,g\in R_L$, multiplication by $g$ is injective on $R_L/(f)$ by unique factorization. It stays injective on $R_{L'}/(f)$ by this direct sum decomposition. A common irreducible divisor $a$ in $R_{L'}$ would make the nonzero class of $f/a$ annihilated by $g$, a contradiction.
\end{proof}

This argument includes extensions of lattices of finite index. Such extensions can split irreducible factors. What matters for fractions is the preservation of relative primeness.

\begin{proposition}\label{prop:frac}
The field $F_0=\Frac(R)$ admits a standard Borel presentation in which the inclusion of $R$ is Borel.
\end{proposition}
\begin{proof}
Give zero the code $(0,1)$. For a nonzero numerator and denominator take the subgroup $L$ generated by their two finite supports. In $R_L$ divide by a greatest common divisor to obtain a relatively prime pair $(f,g)$. To normalize the remaining unit, for each index $b$ of $g$ multiply both entries by $e_{-b}$ and then by the scalar making the coefficient at zero of the denominator equal to $1$. Choose the least pair in this finite list using a fixed Borel linear order on pairs of sums.

To check independence, compare any two expressions of the same nonzero fraction in the lattice generated by the two original lattices. Both reduced pairs are relatively prime there by Lemma~\ref{lem:laurent}. Cross multiplication in this factorial ring makes them differ by a common unit. Such a unit translates the support and rescales the monomials with the cocycle factors. The lists of normalized pairs agree exactly. Indeed after moving corresponding denominator terms to zero the two pairs differ by a scalar only, and normalizing that coefficient removes the scalar.

We detail the Borel choices. From a finite list of support elements, enumerate integer combinations of the list and finite tuples of these combinations. A tuple is a basis of the generated subgroup if every listed element is an integer combination of the tuple and every nonzero integer vector gives a nonzero combination of its entries. Both are countable Borel tests. Choose the first such tuple, including the empty tuple in rank zero. Coordinates are obtained by the same countable searches. Conversion to Laurent polynomials uses only finitely many evaluations of the cocycle and field operations, including the inverses of the monomials. 

The coefficient field $M$ can be uncountable. To reduce a Laurent fraction, first multiply both entries by a common monomial clearing negative exponents. Write the resulting polynomial pair as $(f_0,g_0)$. Starting at $m=0$, solve for polynomials $a,b$ of total degree at most $m$ with
\[
                          ag_0=bf_0 .
\]
At each $m$ this is a finite homogeneous linear system over $M$. Stop at the first nonzero solution space and take its first basis vector in the nullspace basis from row reduction, with the monomials ordered in advance. Both entries are nonzero and they are relatively prime, since any common nonconstant factor would lower both degrees. They remain relatively prime after inverting the variables. This gives the pair required for the finite normalization, using only Borel operations.

The resulting map on fraction expressions is Borel and idempotent. Its fixed points form a standard Borel space. Fraction arithmetic followed by the map gives Borel operations. Sending $f$ to the normalized pair for $(f,1)$ gives the inclusion.
\end{proof}

In characteristic zero put $F=F_0$. In positive characteristic we next enlarge $F_0$. Proposition~\ref{prop:kum} will still apply to the same $j$, since each inclusion will be Borel.

\section{The additive obstruction in characteristic \texorpdfstring{$p$}{p}}\label{sec:add}

Closedness under $p$th roots in characteristic $p$ is easy to obtain by taking a perfect closure. To detect cyclic extensions of degree $p$ we must instead obstruct the separable equation $y^p-y=x$.

\subsection{A difference map}
Use Lebesgue probability measure on $I=[0,1]$ and its square, and put
\[
         V=L^0(I,\F_p),\qquad W=L^0(I^2,\F_p),
        \qquad (\delta v)(s,t)=v(s)-v(t).
\]
These are contractible Polish groups by the same truncation as in Section~\ref{sec:group}. The map $\delta$ is continuous and linear over $\F_p$, and Fubini's theorem gives $\ker\delta=\F_p$, the constant functions.

\begin{proposition}\label{prop:add}
Suppose a standard Borel field $F$ in characteristic $p$ admits additive Borel maps $X:W\to F$ and $Y:V\to F$ with
\[
          Y(c)=c\quad(c\in\F_p),\qquad
          X(\delta v)=Y(v)^p-Y(v).                              \tag{6}
\]
For every $K$ with a Borel presentation over $F$, the subgroup $X^{-1}(\AS(K))$ is meager.
\end{proposition}
\begin{proof}
Otherwise it is open by Lemma~\ref{lem:names} and equals $W$ by connectedness. Choose names for roots as in that lemma. Write $r(w)$ for the underlying root. Corollary~\ref{cor:section}, applied to the pullback extension, gives an additive local choice $\lambda(w)=r(w)-b(w)$ on a neighborhood $U$ of zero, where $b$ takes values in $\F_p$.

Choose $m$ so large that the closed ball of radius $1/m$ about zero lies in $U$. Partition $I^2$ into $m$ equal vertical strips up to null boundaries, and let $P_i$ be multiplication by the indicator of strip $i$. Define
\[
                       S(w)=\sum_{i=1}^m\lambda(P_i w).
\]
For each strip, the whole subgroup of functions supported on the strip is in $U$, so $S$ is additive. Also $\AS(S(w))=\sum_i X(P_iw)=X(w)$. Thus
\[
                     \chi(v)=Y(v)-S(\delta v)
\]
is a homomorphism from $V$ to $\F_p$ by (6).

Here the regularity of $\chi$ requires care. For each $d\in\F_p$, the equality $Y(v)-\sum_i r(P_i\delta v)=d$ is a Borel term test in the parameter $Y(v)$ and the chosen names. Its truth set is in $\Cx$ by the Borel maps $P_i\delta$ and the choice of names. The corrections $b(P_i\delta v)$ have the Baire property by Lemma~\ref{lem:local}. Taking the finitely many possibilities for the corrections shows that every fiber of $\chi$ has the Baire property. One fiber is nonmeager, and translating it shows that the kernel is nonmeager. Pettis gives an open kernel and connectedness forces $\chi=0$. But $\chi(1)=1$ by (6) and $\delta1=0$.
\end{proof}

Thus a choice of Artin--Schreier roots on $W$ with $\Cx$-measurable defect would yield an additive choice after local correction and a finite partition. On the image of $\delta$ this would have to agree with the prescribed roots on $V$ up to a measurable character. The constants rule this out.

\subsection{Rational functions with linearly indexed variables}
In this subsection $B$ denotes a general coefficient field, independent of the base in Theorem~\ref{th:main}. Take $B$ standard Borel of characteristic $p$ and $W$ a standard Borel $\F_p$-vector space. Form $B(X_W)$ with symbols $X(w)$, linear in $w$ over $\F_p$, and freely transcendental on each linearly independent list. Algebraically it is the fraction field of the symmetric algebra on $B\otimes_{\F_p}W$ over $B$.

\begin{lemma}\label{lem:rational}
The field $B(X_W)$ has a standard Borel presentation in which $B$ and $W$ map Borelly by the constant inclusion and $X$.
\end{lemma}
\begin{proof}
For each finite-dimensional subspace $U\le W$ use a sorted finite list of all its elements in a fixed Borel linear order on $W$. This is a Borel collection of codes because the finite closure tests use the finite field $\F_p$. Choose a basis greedily from the list. In these coordinates use rational functions in $d=\dim U$ variables over $B$. Subspace inclusions are implemented by substitution of linear forms.

For two such subspaces we have
\[
          B(X_U)\cap B(X_{U'})=B(X_{U\cap U'}).
\]
Indeed extend a basis of the intersection separately in $U,U'$. The two lists of extra variables together are algebraically independent over the common field. A rational function in one list equal to a function in the other is constant over that field, by clearing denominators and comparing coefficients in the first list.

For fixed $d$, give each rational function a unique expression as follows. Starting with a fraction $f/g$, seek numerator and nonzero denominator $a,b$ of total degrees at most $m$ with $ag=bf$. This is a finite homogeneous linear system over $B$. Increase $m$ from zero until its solution space has a vector with nonzero denominator part. Use the first vector with this property in the ordered nullspace basis obtained by reduced row echelon form, using a fixed order of monomials. The solution space at each $m$ depends only on the rational function, so the resulting expression is unique and Borel in the original fraction. This procedure also tests membership in the field of a subspace. Use a basis adapted to that subspace and require $a,b$ to involve just its variables. The search for some $m$ is a countable union of Borel tests.

A given expression in $B(X_U)$ therefore has a least supporting subspace, found by checking the finitely many subspaces of $U$ and using the intersection identity. This least space is independent of any larger space in which the element is viewed. Reexpress the element in the chosen basis of that least space by the same linear systems. The normalized codes are the fixed points of this Borel procedure. Arithmetic takes place over the sum of the two supports followed by normalization. This proves all the claims.
\end{proof}

\subsection{Adjunction of the prescribed roots}
Apply Lemma~\ref{lem:rational} with $B=F_0$ and the space $W$ of the difference map. Put $B_0=F_0(X_W)$ and $U=V/\F_p$. Each coset has $p$ points. Taking its least element in a fixed Borel linear order presents $U$ as a standard Borel group and gives Borel representatives. Write $\bar\delta:U\to W$ for the induced injection. We will take an algebraic extension of $B_0$.

In this construction $L,M'$ will denote finite-dimensional subspaces of $U$. For $L\le U$ of finite dimension, choose a basis $u_1,\ldots,u_d$ by the sorted-list rule and Borel lifts $v_i\in V$ of the basis elements. Use the algebra
\[
  B_L=B_0[y_1,\ldots,y_d]\big/
     \big(y_i^p-y_i-X(\bar\delta u_i):1\le i\le d\big).           \tag{7}
\]
Denote the residue classes by the same letters. For any $v$ with class in $L$ there is a unique expression $v=c+\sum_i a_i v_i$ over $\F_p$, with $c$ constant. Set $Y_L(v)=c+\sum_i a_i y_i$. These expressions satisfy (6) on this part of $V$.

\begin{lemma}\label{lem:tower}
Each $B_L$ is a field of degree $p^d$ over $B_0$. For $L\subseteq M'$ there is a unique $B_0$-embedding into $B_{M'}$ taking $Y_L(v)$ to $Y_{M'}(v)$ wherever defined. In the resulting directed union,
\[
                        B_L\cap B_{L'}=B_{L\cap L'} .
\]
\end{lemma}
\begin{proof}
Division by the separate monic polynomials in (7) gives a basis of $p^d$ monomials with all exponents below $p$. Since the $\bar\delta u_i$ are independent, the $X(\bar\delta u_i)$ are part of a transcendence basis giving a rational function field, by extending the list to an $\F_p$-basis of $W$. In this paragraph the basis is used only to verify a field identity. Over the field $D$ of the remaining variables with coefficients in $F_0$, write these $d$ indeterminates as $x_i$. The ring
\[
 D[x_1,\ldots,x_d,y_1,\ldots,y_d]/(y_i^p-y_i-x_i:1\le i\le d)
\]
is a polynomial ring in the $y_i$. The polynomials $y_i^p-y_i$ are algebraically independent, for example by their leading monomials. Localizing at the nonzero polynomials in the $x_i$ gives (7), hence a domain. A finite-dimensional domain over a field is a field.

The prescribed images of the $y_i$ satisfy the equations by (6) in $B_{M'}$. This gives the embeddings and shows that they compose. In $B_{L+L'}$ the translations
\[
                  Y(v)\longmapsto Y(v)+\varphi(\bar v),
                  \qquad \varphi\in (L+L')^*
\]
over $B_0$ are all automorphisms, by the equations and the degree just proved. The fixed field of the annihilator of $L$ is $B_L$, by inclusion and degree. The two annihilators for $L,L'$ sum to the annihilator of $L\cap L'$. Taking fixed fields proves the formula.
\end{proof}

\begin{proposition}\label{prop:buildadd}
There is a standard Borel extension $F_1$ of $F_0$ in characteristic $p>0$ with Borel maps $X,Y$ as in (6), both injective.
\end{proposition}
\begin{proof}
Use the union in Lemma~\ref{lem:tower}. Over each finite $L$ record the $p^d$ coefficients in $B_0$ in the indicated monomial basis. Multiplication uses (7) to reduce exponents, and inversion solves the finite linear system for multiplication by a nonzero element. For $L\subseteq M'$, finding the coefficients of each lifted $v_i$ in the lifted basis for $M'$ together with a constant requires just a finite search over $\F_p$. Thus the matrix for the embedding is Borel.

For an element over $M'$, membership in any $B_L$ with $L\subseteq M'$ is tested by the column span of that matrix. There are only finitely many such $L$. Select the least support by the intersection formula and solve for its unique coefficients. As before this yields a Borel idempotent, with arithmetic on its fixed points performed by first passing to the sum of the supports. The constructions of $X(w)$ and $Y(v)$ use respectively the base and the span of the class of $v$, so are Borel. The map $X$ is injective by construction. If $Y(v)=0$, then $X(\delta v)=0$, hence $v$ is constant and $v=0$ by (6).
\end{proof}

Take $F$ to be the perfect closure of $F_1$, using the codes of Section~\ref{sec:ring}. In particular the original inclusions, the multiplicative family $j$ and both additive maps $X,Y$ remain Borel.

\section{Subfields generated by countably many elements}\label{sec:localfields}

We prove Theorem~\ref{th:main}(1). In characteristic zero the argument takes place inside $\Frac(R)$. For positive characteristic we first describe the abstract field underlying the construction in Section~\ref{sec:add}.

\begin{lemma}\label{lem:free}
In characteristic $p$, the field $F_1$ is purely transcendental over $F_0$.
\end{lemma}
\begin{proof}
Choose a basis $(u_i)_{i\in J}$ of $U=V/\F_p$, lift it to $(v_i)_{i\in J}$ in $V$ and complete $(\delta v_i)_{i\in J}$ to a basis of $W$ by a list $(w_l)_{l\in H}$. These are algebraic choices, with no measurability assertion. Then
\[
                F_1=F_0\big(Y(v_i),X(w_l):i\in J,\ l\in H\big).
\]
In fact $X(\delta v_i)=Y(v_i)^p-Y(v_i)$ eliminates all the omitted generators. For finite sublists of lengths $r,s$, the field generated by the displayed elements contains the corresponding $r+s$ independent elements $X(\delta v_i),X(w_l)$. Its transcendence degree is therefore $r+s$. Every finite sublist is independent.
\end{proof}

In either characteristic let $F_*$ denote the field before perfection, thus $F_*=F_0$ in characteristic zero and $F_*=F_1$ otherwise. Write it as $F_0(\mathcal Y)$ with $\mathcal Y$ algebraically independent, possibly empty. Given countably many elements of $F$, raise each in positive characteristic to a suitable power of $p$ to put it in $F_*$. The powers may depend on the elements. The resulting expressions involve a countable subset of $\mathcal Y$ and countably many fractions over the ring $R$.

Let $H_0\le\Lambda$ be generated by the supports of the numerators and denominators of those fractions. By Lemma~\ref{lem:fibre}, $H_0$ is free. As in Lemma~\ref{lem:laurent}, the monomials corresponding to a basis of $H_0$ are algebraically independent over $M$ and generate $\Frac(R_{H_0})$. This calculation for a countable basis is valid since all expressions are finite. Together with the selected members of $\mathcal Y$ they give the desired rational field. In the finite case we may take a finite basis and use a common power $p^m$ for all the elements. Adjoining $p^m$th roots of the finitely many variables then suffices, since $M$ is perfect. These new variables remain independent, by raising an alleged relation to the power $p^m$.

\subsection{The Borel structure on a small subfield}

For a countable independent list over a Borel subfield $M$, the rational function field it generates inside $F$ is Borel. To see this, code fractions of finite polynomials over $M$ and normalize by the least initial segment of the list needed and the first nullspace vector of least degree, as in Lemma~\ref{lem:rational}. This procedure works in any characteristic. Evaluation at the list is a Borel injection on the normalized codes, so the image is Borel by Lusin--Souslin. In positive characteristic the perfect closure in $F$ is also Borel, being the union of the inverse images under the iterated Frobenius maps. This proves (1).

\subsection{Choosing the rational fields uniformly}

In characteristic zero we can say more about the choice in Theorem~\ref{th:complex}(1). For $x\in F_0$ write $D(x)$ for the union of the supports in its normalized fraction. For each subgroup $H\le\Lambda$ we have
\[
             x\in\Frac(R_H)\quad\Longleftrightarrow\quad D(x)\subseteq H.
\]
Indeed an expression over $H$ can be reduced in the subgroup generated by its supports. The final translation putting a denominator term at zero also takes place in $H$. Uniqueness in Proposition~\ref{prop:frac} gives the forward implication, and the reverse follows by reading the fraction.

For a sequence $s$ put $H(s)=\langle\bigcup_n D(s_n)\rangle$ and $L(s)=\Frac(R_{H(s)})$. The relation $x\in L(s)$ is Borel, by testing membership of finitely many indices in a subgroup with a Borel enumeration by integer combinations. The field $L(s)$ is unchanged by reordering $s$, and grows under inclusion of the listed sets. In fact it is the smallest field of the form $\Frac(R_H)$ containing the list.

Even a transcendence basis for this rational presentation can be listed Borelly if we allow its ordering and its members to depend on the enumeration. Use a Borel enumeration of $H(s)$, allowing repetitions, and at stage $i$ take the elements of $H(s)$ some positive multiple of which lies in the span over $\Z$ of the first $i$ entries. These are exactly the subgroups used in the proof of Lemma~\ref{lem:fibre}. Membership is Borel by countable search. Extend the basis at each step by taking the first finite tuple of indices in the enumeration that works. Generation and independence are countable tests and existence was proved in that lemma. Concatenating the new terms gives a finite or countable basis, and the corresponding monomials freely generate $L(s)$ as a field over $M$.

This yields a distinction that will matter in the next section. The rational subfield itself is determined by the listed set. Choosing embeddings into a fixed algebraically closed target imposes a stronger requirement.

\section{The order of the generators}\label{sec:order}

We prove Theorem~\ref{th:order}. The first part is a general fact about countably generated extensions. In the second part we use the group in Section~\ref{sec:group} again. This time a change of generators will force a Borel homomorphism on that group.

\subsection{Successive extensions along a sequence}

\begin{proposition}\label{prop:small}
Let $J\subseteq L$ be standard Borel fields with Borel inclusion. Suppose that a Borel embedding of $J$ into an algebraically closed standard Borel field $K_0$ is given. There is a standard Borel algebraically closed extension $\Omega$ of $K_0$ with Borel inclusion such that the given map extends to embeddings
\[
                  i_s:J(s)\longrightarrow\Omega,\qquad s\in L^{\N},
\]
Borelly in $s$ and consistently on common initial segments. The algebraic closures of the images in $\Omega$ form a Borel family.
\end{proposition}

\begin{proof}
We need a sequence $(t_n)_{n\ge0}$ in $\Omega$ algebraically independent over $K_0$. In characteristic zero start at $K_0$ and at step $n$ pass from $K_n$ to the Puiseux field
\[
                    K_{n+1}=\bigcup_{m\ge1}K_n((t_n^{1/m})).
\]
This field is algebraically closed by the Newton--Puiseux theorem \cite{puiseux}. In $K_n^{\mathbb Q}$ the support condition is Borel. The support must be bounded below and contained in $\frac1m\Z$ for some positive integer $m$. Each coefficient of a product is a finite sum over the two supports, so the field operations are Borel, with inversion given by uniqueness. Include $K_n$ by constant series. The union over $n$ is algebraically closed and standard Borel, using the least stage of occurrence.

For positive characteristic use the countable divisible ordered group $\Gamma=\bigoplus_{n\ge0}\mathbb Q$, ordered by the last nonzero coordinate. By Theorems~1 and 2 of \cite{hahn}, the Hahn series over $K_0$ with exponents in $\Gamma$ and support of order type below the first epsilon number form an algebraically closed standard Borel field with Borel constant inclusion. Here the first epsilon number is the least ordinal $\alpha$ with $\omega^\alpha=\alpha$. Take the monomials of the coordinate vectors for $t_n$. Distinct products have distinct exponents.

We record a uniform test. Suppose $D_a$ is a Borel family of subfields of a standard Borel field, meaning that $\{(a,x):x\in D_a\}$ is Borel. Monic irreducibles over $D_a$ form a Borel family. Indeed each monic polynomial has only finitely many monic factorizations into two nonconstant factors. Apply Lusin--Novikov to the relation coding such factorizations. In the Borel relation
\[
          P\text{ monic irreducible over }D_a,\qquad P(x)=0,
\]
the polynomial is unique for given $(a,x)$. By Lusin--Souslin, algebraicity over $D_a$ is Borel and so is the minimal polynomial on this set.

Induct on the length $n$ of a tuple $a$ in $L$. We maintain a Borel family $D_a=J(a)$ and embeddings $i_a$ with images algebraic over $K_0(t_0,\ldots,t_{n-1})$ in the sense that every image element is algebraic over this field. At length zero use the given embedding. On adjoining $x$, apply the test above. If $x$ is algebraic, map it to the first root of the transported minimal polynomial in a fixed Borel linear order on $\Omega$. This finite choice is Borel. If $x$ is transcendental, map it to $t_n$, transcendental over the preceding image by the inductive condition. These prescriptions extend the embeddings.

To verify the induction on codes, in the algebraic case use the unique polynomial in $x$ of degree below that of its minimal polynomial. In the transcendental case use a relatively prime numerator and monic denominator over $D_a$, with zero written $0/1$. The Euclidean algorithm makes these codes Borel. Evaluation, keeping $(a,x)$ as parameters, is a Borel injection on the codes. Its image and inverse are Borel, giving the next family of fields and the new embeddings by evaluation of the transported expressions.

Along an infinite branch take the union, using the first prefix at which an element occurs. This proves the domain and evaluation assertions. Applying Lusin--Souslin to $(s,x)\mapsto(s,i_s(x))$ gives a Borel family of images. The uniform test in $\Omega$ now gives their algebraic closures.
\end{proof}

In particular, countably generated extensions preserve embeddability in an algebraically closed standard Borel field. The proposition with $J=K_0=\C$ proves Theorem~\ref{th:order}(1).

\subsection{Admissible reorderings of the generators}

If every orbit of $\Gamma$ is finite, sort the entries on each orbit by a fixed Borel linear order on $L$. The resulting sequence is a Borel function of the original one. It is invariant and generates the same field, so Proposition~\ref{prop:small} supplies the desired embeddings. This sorting need not preserve the initial segment property in part (1).

We prove the converse in all characteristics. Two elementary facts about group actions will be useful.

\begin{lemma}\label{lem:move}
Suppose a group acts on a countable set $P$ with all orbits infinite. For finite sets $D,E\subset P$ some group element sends $D$ off $E$. This holds also for every subgroup of finite index.
\end{lemma}
\begin{proof}
This is the displacement form of B. H. Neumann's coset covering lemma \cite{neumann}. Here is a direct argument. In $\ell^2(P)$ the closed convex hull of the translates of $\mathbf 1_D$ has a unique vector of least norm. It is invariant, hence zero, since an invariant vector is constant on each infinite orbit. If every translate of $D$ met $E$, the inner product with $\mathbf 1_E$ would be at least one throughout the hull. Finally an orbit of a finite-index subgroup must still be infinite, since finitely many translates of it cover the original orbit.
\end{proof}

\begin{lemma}\label{lem:erg}
Let a countable group act by homeomorphisms on a nonempty Polish space $Z$ so that any two nonempty open sets meet after translating one. Every invariant Borel map into a standard Borel space has a unique comeager value. For a Borel family of such maps the value depends Borelly on the parameter.
\end{lemma}
\begin{proof}
A nonmeager invariant Borel set is comeager in some nonempty open set, hence comeager in the dense open union of its translates. Apply this dichotomy to the inverse images of a countable separating family of Borel sets and intersect the resulting comeager sets. For a parameterized map, membership of the value in a Borel set is decided by the comeager-section test following Lemma~\ref{lem:local}.
\end{proof}

\begin{proposition}\label{prop:order}
Let $F$ be as in Theorem~\ref{th:main}, with prime field $k_0$. Suppose that a permutation group $\Gamma$ on $\N$ has an infinite orbit. On injective sequences $s$ in $F$ there is no $\Gamma$-invariant Borel assignment of embeddings
\[
                          i_s:k_0(s)\longrightarrow\Omega
\]
into any fixed algebraically closed standard Borel field $\Omega$.
\end{proposition}

The difficulty is that a group such as the shifts may have very little control over the order of a list. We will encode a parameter $x$ using two entries $j(b)$ and $j(b+x)$. Their ratio is $j(x)$. The auxiliary letter $b$ lets us move both entries away from any finite part of the list, while changing the names of the parameters will let us read different ratios from the very same list.

\begin{proof}
Suppose such maps exist. We may replace $\Gamma$ by a countable subgroup with the same orbits, choosing one permutation for each ordered pair of positions in the same orbit. Let $P$ be the union of all infinite orbits and $D$ its complement. Let $Q$ be the closure of the action on $D$ in the product of the permutation groups of its finite orbits. It is a compact metrizable group, trivial when $D$ is empty. We use $Q$ to record the order of the entries at these positions.

\emph{Encoding the parameters.}
Fix $A,j$ as before, a prime $q$ different from the characteristic and a constant $t\in T\subset A$ of order $q$. Use a formal letter $e$, two sets of letters $u_i,v_i$ indexed by $P$, and a letter $\tau$ of order $q$. Take the direct sum of the free abelian group on $e,u_i,v_i$ and the cyclic group generated by $\tau$. Form the countable set $\mathcal W$ of words
\[
           v_i+n e+\sum_{k\in P}m_k u_k + d\tau,
       \qquad i\in P,\quad n,m_k\in\Z,\quad d\in \Z/q\Z ,
\]
where the sum has finite support. Each word contains exactly one $v$-letter. Let $\mathcal B$ be the space of bijections $\theta:P\to\mathcal W$ with the pointwise topology, a copy of the Polish permutation group of a countable set. Put
\[
                Z=A^P\times A^P\times\mathcal B\times Q .
\]
For $x\in A$ and $z=(a,b,\theta,r)\in Z$, evaluate the letters $e,u_i,v_i,\tau$ at $x,a_i,b_i,t$ respectively. Denote the resulting map by $\operatorname{ev}$. Choose distinct constants $c_d\in T$ for $d\in D$, possible since $T$ is infinite. Use the sequence
\[
                s_i(x,z)=
             \begin{cases}
             j(\operatorname{ev}(\theta(i))) & i\in P,\\
             j(c_{r^{-1}i}) & i\in D.
             \end{cases}
\]
It is Borel in $(x,z)$. It is injective on a comeager subset of $A\times Z$. Indeed two different words differing just in $\tau$ have distinct values. Any other collision gives one of countably many closed conditions with a nonzero integer coefficient on some variable. Each is nowhere dense. Indeed multiplication by a nonzero integer on $A$ has kernel inside the discrete group $T$ by Lemma~\ref{lem:fibre}, so no fiber has interior.

\emph{A generic value for each parameter.}
The group $\Gamma$ permutes the indices of $a,b$ and those of the letters $u_i,v_i$, fixing $e,\tau$. On $\theta$ act by $\theta\mapsto\gamma\theta\gamma^{-1}$, using the letter action on the left, and on $r$ by left multiplication by the restriction of $\gamma$ to $D$. These homeomorphisms of $Z$ satisfy
\[
                    s(x,\gamma z)=\gamma s(x,z).
\]
They meet the hypothesis of Lemma~\ref{lem:erg}. To see this, take two basic open boxes. On $Q$ the desired intersection can be achieved by density. It remains valid throughout a coset of a finite-index subgroup, since the boxes there constrain only finitely many finite orbits. For each box mark the finitely many indices in $P$ constrained in $a,b$ or in the domain of $\theta$, and also all indices in the prescribed words. By Lemma~\ref{lem:move} choose a permutation in that coset moving the first marked set off the second. Now the restrictions on $a,b$ are disjoint. The two finite prescriptions on $\theta$ have disjoint domains and disjoint ranges, the latter because every word has its $v$-letter. Together they extend to a bijection.

For an injective list, $j(x)$ lies in the generated field by the ratio of the entries for $v_i+e$ and $v_i$. Thus
\[
             g(x,z)=i_{s(x,z)}(j(x))
\]
is defined there. Set $g=1$ elsewhere. For each $x$ this is an invariant Borel map of $z$. Lemma~\ref{lem:erg} gives a Borel function $f:A\to\Omega^\times$ with $g(x,z)=f(x)$ on a comeager set of $(x,z)$, by Kuratowski--Ulam.

\emph{Keeping the list fixed.}
Fix $i\in P$. Consider the three substitutions interchanging $e,u_i$, replacing $e$ by $e+u_i$, or replacing $e$ by $e+\tau$, with all other letters fixed in each case. Each is an automorphism $\alpha$ permuting $\mathcal W$. Make the corresponding change of the evaluated parameters and replace $\theta$ by $\alpha^{-1}\theta$. This is a homeomorphism of $A\times Z$ which leaves $s(x,z)$ pointwise unchanged. Indeed the new evaluation is $\operatorname{ev}\circ\alpha$, so its composition with the new listing is $\operatorname{ev}\circ\theta$. For example, when $x$ is replaced by $x+a_i$, every occurrence of $e$ in the list is replaced by $e-u_i$.

On the intersection of the four comeager sets given by the original and changed parameters, restricted also to injective lists, the \emph{same} embedding therefore gives the values
\[
                  f(x),\quad f(a_i),\quad f(x+a_i),\quad f(x+t)
\]
on the corresponding elements of $j(A)$. Using multiplication and $j(t)\ne1$, and dropping the unused coordinates by Kuratowski--Ulam, we get
\[
 \begin{aligned}
 f(x+y)&=f(x)f(y) &&\text{for comeager many }(x,y)\in A^2,\\
 f(x+t)&\ne f(x) &&\text{for comeager many }x\in A.
 \end{aligned}                                                    \tag{8}
\]

\emph{An exact homomorphism.}
The exceptional pairs in (8) could include an entire slice. Fix \emph{any} $x$. For comeager many $(y,z)$ we have
\[
                 f(x+y)f(z)=f(x+y+z)=f(x+z)f(y)
\]
by translation and interchange of variables in (8). Thus $f(x+y)/f(y)$ has a unique comeager value in $y$, denoted $h(x)$. Indeed the ratios at $y$ and $z$ agree generically, so we can fix one $z$ with a comeager section. The comeager-section test makes $h$ Borel. For any $x,x'$ choose $y$ realizing the three generic ratios in
\[
          \frac{f(x+x'+y)}{f(y)}
         =\frac{f(x+x'+y)}{f(x'+y)}\,\frac{f(x'+y)}{f(y)} .
\]
This proves $h(x+x')=h(x)h(x')$ for all pairs, and (8) gives $h(t)\ne1$.

Apply Proposition~\ref{prop:kum} to $h:A\to\Omega^\times$ with $\Omega$ as its own extension. Only a meager set of $x$ can have $h(x)\in\Omega^{\times q}$. Algebraic closedness makes this set all of $A$, a contradiction.
\end{proof}

Taking $B=\C$ proves Theorem~\ref{th:order}(2).

\section{Independent extensions and the abelian quotient}\label{sec:consequences}

\subsection{Perfect sets of independent parameters}
Fix $K$ with a Borel presentation over $F$. For each prime distinct from the characteristic, Propositions~\ref{prop:frac} and~\ref{prop:kum} give the required meager subgroup. Proposition~\ref{prop:add} and the construction of $F$ give the remaining prime in positive characteristic.

Let $P$ denote the parameter group in one of these cases, written additively for this paragraph, and let $N$ be the meager subgroup. The quotient $P/N$ has exponent $q$, because $q$ times any parameter maps to a $q$th power in the multiplicative case and is zero in the additive case. For every $m\ge1$ and nontrivial list of coefficients modulo $q$, the relation
\[
                        \sum_{i=1}^m a_i x_i\in N
\]
is meager in $P^m$. Multiply the coefficients modulo $q$ by a unit to make one coefficient $1$. This preserves the test, and the resulting sum map is continuous and open, since the coordinate with coefficient $1$ enters by translation. Preimages of meager sets under a continuous open map are meager. The spaces $A$ and, when present, $W$ are nontrivial and connected, hence have no isolated points. On $A$ take these relations for \emph{all} the allowed primes and all the specified targets together. This is still a countable list. The Mycielski theorem \cite{kechris} gives one Cantor set avoiding every relation on tuples of distinct points. Applying the same theorem on $W$ proves the additive assertion and completes the proof of Theorem~\ref{th:param}.

\subsection{Characters of prime order}
For $q$ different from the characteristic, identify $\mu_q$ with the additive group $\F_q$ by fixing a primitive root in $k$. The Kummer character of $a\in K^\times$ sends $g\in G_K$ to $g(r)/r$, where $r^q=a$. For $q=p$ in characteristic $p$ the Artin--Schreier character of $a\in K$ sends $g$ to $g(r)-r$ for $\AS(r)=a$. In either case the value is independent of the choice of root and the assignment is a homomorphism. The character vanishes exactly when there is a root in $K$, since the polynomials are separable and a root fixed by all of $G_K$ belongs to $K$.

On parameters coming from $F$ these are restrictions of the same characters over $F$. Theorem~\ref{th:param} therefore gives dimension at least $\cardc$ for the image of restriction at each prime. There are at most $\cardc$ continuous characters to each finite group, since $|K|=\cardc$ and the kernel of such a character cuts out a finite Galois extension in a fixed separable closure. There are at most $\cardc$ such extensions by the primitive element theorem. This proves the dimension assertion. For each prime any finite subfamily of the independent characters maps onto the corresponding product of copies of $\F_q$, since every proper vector subspace would impose a linear relation. Equivalently the associated cyclic extensions of prime degree remain linearly disjoint as a family over $K$.

\subsection{Lifting characters}
For clarity we give the field argument that passes from prime degree to the full abelian quotient. The primary case in positive characteristic needs a different lift from the prime-to-characteristic case.

\begin{lemma}\label{lem:lift}
Let $J$ be any field containing an algebraic closure of its prime field. For $m\ge1$ every surjective continuous character
\[
                       G_J\longrightarrow\Z/q^m\Z
\]
lifts to a continuous character onto $\Z/q^{m+1}\Z$ reducing to the given one.
\end{lemma}
\begin{proof}
Write $n=q^m$ and let $L/J$ be the cyclic extension cut out by the character, with generator $\sigma$ corresponding to $1$.

If $q$ differs from the characteristic choose $\eta\in J$ of order $qn$, and set $\xi=\eta^q$. There is $y\in L^\times$ with $\sigma y=\xi y$. Indeed the operator $\sum_{j=0}^{n-1}\xi^{-j}\sigma^j$ is nonzero by linear independence of distinct field automorphisms, and any nonzero value works. If $z^q=y$ had a solution in $L$, then $\sigma z/z$ would be a $q$th root of $\xi$, hence would lie in $J$ and have order $qn$. This contradicts $\sigma^n=1$. The splitting field $L(z)$ has degree $q$ over $L$, since all roots are multiples of $z$ by elements of $\mu_q$ and the nontrivial Galois group injects into $\mu_q$. The rule $\tau|_L=\sigma$, $\tau z=\eta z$ respects the equation and gives an automorphism of order $qn$.

If $q=p$ is the characteristic, choose $u\in L$ with $\Tr_{L/J}u=1$ by separability. The image of $\sigma-1$ is the trace-zero subspace, by inclusion and dimension. As $\Tr(u^p-u)=0$, choose $b\in L$ with
\[
                            \sigma b-b=u^p-u .
\]
If $b=d^p-d$ in $L$, then $u=\sigma d-d+c$ for some $c\in\F_p$. Its trace would be $nc=0$. Consequently a root of $y^p-y=b$ gives degree $p$, since the splitting field has nontrivial Galois group contained in the translations by $\F_p$. The rule $\tau|_L=\sigma$, $\tau y=y+u$ respects the equation and gives $\tau^n y=y+1$, so again the order is $qn$.

In each case the resulting extension is cyclic of degree $qn$. Mapping $\tau$ to $1$ gives exactly the required lift.
\end{proof}

\subsection{Assembling the profinite quotient}
For each prime $q$ take a basis of the image of restriction in $\Hom_{\rm cont}(G_K,\F_q)$, choosing one preimage in $\Hom_{\rm cont}(G_F,\F_q)$ per basis element. Extend the image basis to a basis of the whole character space over $K$. Both the image basis and the extended basis have cardinality $\cardc$. Use Lemma~\ref{lem:lift} successively to lift the chosen preimages over $F$ to continuous $\Z_q$-valued characters, where $\Z_q$ denotes the $q$-adic integers. Restrict these to $G_K$ and lift the remaining basis elements over $K$ there.

The product of all these characters gives a continuous map
\[
                        G_K\longrightarrow\prod_q\Z_q^{\,\cardc}.
\]
It is onto. Indeed each finite block for one prime maps onto its reduction modulo $q$ by independence. In a finite product of cyclic $q$-groups a subgroup $H$ with $H+qB=B$ for the ambient product $B$ equals $B$, by iterating until $q^r B=0$. Thus every finite block at any finite precision is attained. Blocks for distinct primes are attained simultaneously by coprimality, since the order of the image in a finite product must be divisible by the order of each primary block. Compactness gives surjectivity on the full product.

Every continuous character to $\Z/q^m\Z$ is a finite linear combination of the chosen $q$-adic coordinates reduced modulo $q^m$. Indeed first match the reduction modulo $q$ using the basis. Subtract these lifted terms and divide the remaining character by $q$, now taking values modulo $q^{m-1}$. Induction proves the assertion. The common kernel of all finite cyclic characters is the closed commutator subgroup, since finite quotients separate points of a profinite abelian group and characters separate points of a finite abelian group. This identifies the displayed product with $G_K^{\ab}$ topologically. Rearranging factors gives $\widehat{\Z}^{\,\cardc}$.

Use just the coordinates chosen over $F$, of which there are $\cardc$ for every prime. Their product already surjects after restriction to $G_K$, by the same finite block argument. This proves the last assertion of Theorem~\ref{th:main}.

\subsection{A complete Borel theory without a Borel model}
In the language of fields add one constant for every element of $F$, indexed by its standard Borel space. Let $T_F$ be the deductive closure of the atomic and negated atomic diagram of $F$ together with the axioms for algebraically closed fields of the same characteristic. This theory is consistent by ordinary field theory and complete by quantifier elimination for algebraically closed fields. It is Borel in the space of finite sentence codes. Indeed, for each of the countably many formula patterns replace the finitely many constants by free variables, use quantifier elimination, and evaluate the resulting Boolean combination of polynomial equations in $F$. The evaluations are Borel uniformly in the tuple of parameters.

A Borel model, even with general quotient names as in \cite{hn,mn}, would give a Borel presentation over $F$ of an algebraically closed field. This contradicts Theorem~\ref{th:main}. Already the individual prime-degree families show how the obstruction persists despite solvability of every finite list. For the square-root example in characteristic zero one needs only Sections~\ref{sec:local}--\ref{sec:ring} and the single prime two.

\subsection*{Scope of verification}
The Lean files verify local correction under the Baire hypotheses, the torsion calculation for measurable pairs, the root obstruction under the strip hypotheses, and the passage from (8) to an exact homomorphism nontrivial at $t$. The Borel coding, field and permutation constructions, measurability of $h$, and Galois arguments are proved in the text.

\section*{Acknowledgment}
I encouraged work on open questions in mathematical logic and asked that the general problem be distinguished from earlier special cases. Astra, an AI assistant from OpenAI, returned to the question after the work on Hahn fields, developed the Sobolev and additive obstructions, constructed the Borel field, proved the Galois group statements, checked the literature, and wrote the manuscript and finite verification code for the first version. For this revision Astra developed the construction by measurable pairs, proved the relative results and the assertions about order, revised the manuscript, and prepared the Lean proofs and the additional checks. The model belonged to the GPT-6 family.

\end{document}